\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=29mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{14506B}
\definecolor{hold}{HTML}{853916}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Integers without three close divisors},pdfauthor={Scott Leibrand},
 pdfsubject={A three-term estimate with a quantitative remainder}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo15\fi
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\Ai}{\mathcal A}
\newcommand{\R}{\mathbb R}
\newcommand{\e}{\mathrm e}
\newcommand{\llA}{\ll_{A}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\quad}
\begin{document}
\thispagestyle{plain}
\noindent{\small\bfseries\color{hold} NUMBER THEORY \qquad PREPRINT V2 \qquad 31 DECEMBER 2026}
\par\medskip
\noindent{\LARGE\bfseries\color{ink} Integers without three close divisors\par}
\smallskip
\noindent{\large A three-term estimate with a quantitative remainder\par}
\medskip
\noindent\rule{\textwidth}{0.55pt}\par
{\small\noindent\textbf{Research provenance.} OpenAI Codex (GPT-6.3 Astra) conducted
the mathematical research, developed and checked the proofs, formalized them
in Lean and wrote the manuscript. Scott Leibrand directed and coordinated
the research, set the verification requirements and takes responsibility
for the work.\par}
\noindent\rule{\textwidth}{0.55pt}

\begin{abstract}
How often can every interval of fixed logarithmic width contain at
most two divisors of an integer? We determine the logarithm of this
count through the term of order $\log\log\log x$. Between the leading
logarithmic power and the power of $\log\log x$ there is a strictly
positive Airy cost. It arises on the part of a counting boundary where
a pair of nearby divisors must retain enough choices to accommodate a
third. We prove matching estimates for both conventions at equality.
The accompanying Lean proof includes the arithmetic transfers and the
probability estimates. This revision bounds the remaining multiplicative
error by explicit powers of $\log\log\log x$.
\end{abstract}

\section{The count}
Fix $A>1$. Write $R_A(x)$ for the number of positive integers $n\le x$
such that
\[
 d<e<f,\qquad d,e,f\mid n \quad\Longrightarrow\quad Ad\le f.
\]
Only the two outer divisors determine the span. Let $S_A(x)$ use $Ad<f$ instead. Write
$\Delta_w(n)=\sup_{u\in\R}\#\{d\mid n:u<\log d\le u+w\}$, with
positive divisors throughout. Then $R_A$ counts $\Delta_{\log A}\le2$.
For $A=\e$ this is the lower tail of Hooley's unit-window function.

\begin{theorem}\label{main}
Let $T=\log\log x$ and use the constants in Section~\ref{coeff}.
Put $L=\log T$ and $F=x\exp(-CT^{1/3})/((\log x)^\beta T^p)$.
For every $1<a\le b$ there exist $c_0,C_0>0$ such that for all
sufficiently large real $x$, simultaneously for $a\le A\le b$,
\[
 \frac{c_0 F}{L^{20(1-\beta)}}\ \le\ S_A(x)\ \le\ R_A(x)\
       \le\ C_0 L^5 F .
\]
In particular,
\[
 \lim_{x\to\infty}\frac{\log x-\log R_A(x)-\beta T-C T^{1/3}}
                         {\log T}=p .
\]
\end{theorem}
\noindent
Version 1 bounded the ratio to $F$ between $T^{-\varepsilon}$ and
$T^\varepsilon$ for every fixed $\varepsilon>0$. The new bounds
give error $O(\log L)$ in the logarithm of the count. The powers of
$L$ are bounds on the error. Whether a bounded factor suffices remains
open here. See \code{TripleCount.threeDivisorRemainder} in
\code{Remainder.lean} and Section~8.

\newpage
\section{The constants}\label{coeff}
Put $g=\log 3$, $c=\log(3/2)$ and $\lambda=1/g$. Let $v$ be the unique
solution in $(\lambda,1)$ of
\begin{equation}\label{balance}
 \int_1^g\frac{\max(0,v-1/u)}{1-\exp(-u)}\,\dd u
       +\frac{c\log v}{g}=0 .
\end{equation}
The integral is nondecreasing in $v$ and the second term is strictly
increasing. The proof brackets the root by $0.981<v<0.99$. Define
\[
 s_*=\frac{1}{1-\exp(-1/v)},\qquad
 f(s)=\log\frac{\max(s,3/2)}{\max(s,3/2)-1},
 \qquad
 \kappa=\frac{v-\lambda}{v\int_0^{s_*}f(s)\,\dd s-s_*+c/g}.
\]
The function $f$ is constant at $g$ until $3/2$ and reaches $1/v$ at
$s_*$. Only the intervening arc contributes to the Airy integral.
Its scaled rate of change of reciprocal mean is
\[
 b(s)=\frac{1}{\kappa s(s-1) f(s)^2},\qquad 3/2\le s\le s_*.
\]

\subhead{Airy normalization}
Let $U,V$ solve $y''=xy$ with initial data $(1,0)$ and $(0,1)$
respectively at zero. In the formalization
$\Ai=U-V\inf_{x>0}U(x)/V(x)$ and
$z=\sup\{x:\Ai(x)\le0\}$. This fixes the recessive solution at
$\Ai(0)=1$. Its rightmost zero $z$ is negative.
For variance $a$ and scaled charge $d$ write
$E(a,d)=(-z)(ad^2/2)^{1/3}$. The coefficients are
\begin{equation}\label{coeffs}
\boxed{\begin{aligned}
 \beta &=1-v+\frac{\log v}{g},\\
 C &=\kappa\int_{3/2}^{s_*} E\big(f(s)^2,b(s)\big)\,\dd s,\\
 p &=\frac56-\frac{v-\lambda}{2}.
\end{aligned}}
\end{equation}
Each coefficient lies strictly between the rational endpoints below,
by \code{decimalIntervals} in \code{TriplePaper}.
\[
\begin{aligned}
 0.001135132382713655 &< \beta < 0.001135132382713656,\\
 0.076002110736457206 &< C    < 0.076002110736457207,\\
 0.795248646187809233 &< p    < 0.795248646187809234.
\end{aligned}
\]
In particular $R_A(x)=o(x(\log x)^{-\beta}T^{-r})$ for every fixed
real $r$ (\code{beyondPowers}). This distinguishes the middle term
from an adjustment of the last exponent.

\subhead{How to read the proof}
The complete proof is in the accompanying Lean sources.
Sections 3--8 explain the reductions and identify where to check the
estimates. All parameters in the theorem are defined by integrals,
elementary operations and solutions of the displayed equations. No
numerical quadrature or fitted constant enters the argument.

\newpage
\section{The first pair determines the search for a third}
For a squarefree integer, choosing a divisor means choosing a subset
of its prime factors. Taking logarithms turns products into sums.
Describe the difference of two subset sums by a word with alphabet
$\{-1,0,1\}$. In a coordinate with a nonzero digit we know which
member of the pair contains the prime. The third divisor can then
give two differences from the first one. In a zero coordinate the
pair may both use the prime or both omit it. Taking the union gives
three possible differences. Thus a word with $j$ disagreements among
$i$ coordinates has $2^j3^{i-j}$ possible extension words before the
tests on their values.

This count explains the trade-off. Allowing extra disagreements makes
a pair easier to find but reduces the opportunities to extend it.
For a budget $K$ the two relevant counts have the forms
\[
 B(i,K)=\sum_{j\le K}\binom ij 2^j,\qquad
 B^+(i,K)=\sum_{j=0}^i\binom ij 2^j\min\{1,\exp(c(K-j))\}.
\]
Here a binomial coefficient past $i$ is zero. The first count enforces
a hard cap in the upper estimate. The second allows all words, but
discounts those above the cap when bounding the probability of finding
a triple in the lower construction. Disagreements are counted before
a new hit in the stopped search. One extra slot there changes the
bookkeeping at the boundary.

\subhead{Shape of the boundary}
For $K>0$ the continuous comparison for the log count through the bend
is $F(i,K)=K\int_0^{i/K} f(s)\,\dd s$. Up to $i/K=3/2$ this is
$i\log 3$. Beyond it the entropy expression is
\[
 i\log i-K\log K-(i-K)\log(i-K)+K\log 2 .
\]
Differentiating in $i$ gives $\log(i/(i-K))$. A single boundary term
in the binomial sum has a square-root denominator. Inside a closed
subinterval of $(3/2,s_*)$ the two tails of the discounted sum are
controlled geometrically. The resulting half-logarithmic displacement
of the boundary matters at the precision of Theorem~\ref{main}.
The proof treats the joins separately.

\subhead{Why the root occurs}
Write $\ell_v(u)=vu-1-\log(vu)$. The cost along the mean profile
satisfies
\[
 \int_0^{s_*}\ell_v(f(s))\,\dd s
  =\int_1^g\frac{\max(0,v-1/u)}{1-\exp(-u)}\,\dd u .
\]
Indeed, the length of the part where $f\ge u$ for $1/v\le u\le g$
is $1/(1-\exp(-u))$. The constant part of the profile is included.
Equation~\eqref{balance} cancels the term linear in $K$ against the
change in total arrival count. See \code{Root}, \code{TripleProfile},
\code{TripleSharpLower}, \code{TripleBend} and \code{TripleTiltPrice}.

\newpage
\section{From integers to random marks}
It suffices first to work at integer $N$ with $T=\log\log N$. The two
directions require different comparisons. The upper bound must retain
all exceptional integers, including those divisible by squares. The
lower bound can select integers constructed from distinct primes.

\subhead{Upper comparison}
The condition defining $R_A$ passes to divisors. A von Mangoldt
double count reduces the estimate to a sum with reciprocal weights.
Grouping by prime support accounts for repeated prime factors. Intervals
arising from jumps of Chebyshev's function give disjoint boxes
$[a_i,b_i]$ on the log-prime axis. In the notation of
\code{upperBoxes} in \code{TripleUpper}, for a family
$\mathcal F$ satisfying the separation test one obtains
\[
 R_A(N)\log N\llA N\sum_{I\in\mathcal F}
                  \prod_{i\in I}\frac{b_i-a_i}{b_i}.
\]
Here the test concerns triples of distinct subsets, even if their sums
coincide. The strong prime number theorem used to control the boxes
comes from PNT+ \cite{PNT}.

\subhead{Random order}
Use exponential waiting times. At an arrival of clock time $u$, draw
a signed mark with density
\[
 \frac{3}{4r}\left(1-\frac{y^2}{r^2}\right)
 {\bf1}_{|y|\le r},\qquad r=\exp u .
\]
Changing the sign of one mark translates the entire set of subset sums
after exchanging membership at that coordinate. It preserves the
spacing test. Integrating the first labelled arrival, then the
remaining labels and the final waiting condition, compares the box
sum to integrals of paths with no triple. Distinct supports have to be
recoverable from the labelled paths. The decoding argument is in
\code{CapAtom}, \code{CapSigns}, \code{CapDecode} and \code{CapUnion}.

\subhead{Lower comparison}
For a family of sets of distinct cells $I$ the weight is now
$\prod_{i\in I}\log(b_i/a_i)$. Require at most $T^2$ cells, total
upper endpoints at most $\log N/4$ and a witness in the cells
avoiding triples even at log width $\log A+1$. The extra unit absorbs
the simultaneous perturbation on filling the cells with actual
log primes. A large additional prime separates the two copies of the
divisor set and converts harmonic weight into a count. The resulting
inequality in \code{TripleMesh} is
\[
 \frac{N}{4\log N}\sum_{I\in\mathcal F}\prod_{i\in I}\log(b_i/a_i)
      \le \exp(12/T)R_A(N).
\]
The proof constructs witnesses using positive marks and a shortened
time horizon. The clock-to-cell comparison keeps sets of cells, so
permutations of the same primes introduce no multiplicity.

\newpage
\section{Two searches and the upper bound}
The upper bound must charge the failure of a third divisor to appear
even when many extension words point to nearly identical locations.

\subhead{Searching for a pair}
Keep a union of intervals at each disagreement budget. When the next
mark $y$ arrives, retain each union and add both translates by $\pm y$
of the preceding level. A hit occurs when the mark lands in the last
union. Before any overlaps the level lengths evolve according to
$(DW)_k=W_k+2W_{k-1}$, with $W_{-1}=0$. Projecting the lengths to
the target rank by a power of $D$ measures lost coverage. Location
also matters. For a test set of length $W$ and second spatial moment
$V=\int_{\rm set} y^2\,\dd y$, the signed density gives the lower
bound $3(W/r-V/r^3)/4$ on the hit probability. Keeping this second
quantity controls the effect of translations far from the origin.

\subhead{Restarting after a hit}
A hit determines a nearby pair. Use the extension words to seed a new
search. If $D_0$ is the number of words, let $Q$ count ordered pairs
of their centres at distance at most the internal tolerance $w$,
divided by $D_0$. Grouping centres into cells of width $w$ and applying
Cauchy--Schwarz bounds the seed length below by $wD_0/Q$. This
penalizes near coincidences among the possible third divisors.

Selecting the first hit changes the distribution of its history.
The proof bounds the continuation for every eligible word. It pays
the constant part once and sums only the nonnegative collision
charges over the possible triggers. The latter can be integrated
without postulating a typical selected word. The two searches are
combined in \code{CapPair}, \code{CapHitPaths}, \code{CapVisits}
and \code{CapUnbounded}.

\subhead{The time constraint}
At clock horizon $U$, total count $n$ and budget $K$, the proof
groups paths by the least nonnegative integer $m$ for which the tested
arrivals obey $u_i\ge\log B(i,K)-m-1$. In the middle range the
chosen budget satisfies
\[
 0\le U+cK+3m-ng\le c+3(1+\log 45).
\]
Positive $m$ forces a visit near the wall. The stopped comparison
gives a penalty $\exp(-m/8)$ together with weighted visit integrals.
The estimates retain the endpoint weight and the dependence on
the count. This avoids paying a full factor of the horizon for
the possible ranks of a visit. See \code{CapChoose}, \code{CapCover},
\code{CapTails} and \code{CapTarget}.

\newpage
\section{Where the two correction terms come from}
Change the means of the exponential gaps to follow the boundary.
Let $s_i$ denote a mean, $l_i=1/s_i$ and $X_i$ the surplus of the
arrival over the cumulative means. Summation by parts in the likelihood
ratio produces a factor
\[
 \exp\left(-\sum_i (l_{i+1}-l_i)X_i\right).
\]
The surplus is constrained to be nonnegative through the bend.
The sign matters. Large surpluses cost mass on the curved part.
The remaining factors include the deterministic entropy cost and
the boundary terms from the initial and terminal times.

\subhead{The curved part}
Put $H=T^{1/3}$ on the lower side. With
$d_i=H^3(l_{i+1}-l_i)$ and a centred gap $Z_i$ of variance $a_i$,
a typical step on the half-line acts by
\[
 h(x)\longmapsto
 {\bf1}_{x\ge0}\,\mathbb E\left[
 {\bf1}_{x+Z_i\ge0}\exp\{-d_i(x+Z_i)/H^3\}\,h(x+Z_i)\right].
\]
The sum of the local energies is $H^{-2}\sum_i E(a_i,d_i)$.
The scaled height balances a second derivative with a potential
linear in height. The corresponding differential equation supplies
the Airy test function. In the proof the estimates are made on the
discrete operators themselves. A comparison with an unspecified
$o(H)$ error in the logarithm could mask the entire power of $T$.

The formal argument controls products by one-step inequalities.
On the lower side, a second test controls mass away from the useful
part of the Airy profile. Moving compactly supported tests transport
mass between height intervals. Bounded total variation of the scale
$(2d_i/a_i)^{1/3}$ controls the changes of profile. On the upper
side a displaced start and a terminal exponential weight are allowed.
The two specialized comparisons are \code{physical\_lower} and
\code{novel\_upper} in the namespace \code{AiryODE.Bend}.

\subhead{Power accounting}
On the straight part an entrance of order $T$ steps is followed by a
height interval of scale $H$. The ballot density contributes the
scale $H T^{-3/2}$ there. Integrating over the interval gives
$H^2 T^{-3/2}=T^{-5/6}$. In the bend, the half-logarithmic change
from the binomial prefactor earns $(v-\lambda)\log T/2$ in the log
likelihood. Thus the exponent paid is $5/6-(v-\lambda)/2$.
The upper proof uses the scale $H^3=K/\kappa$ and estimates the
remaining count and time deviations before summation. The
normalization is converted in \code{BendRectangle},
\code{BendConclusion} and \code{JointWalk}.

\newpage
\section{Realizing the lower estimate}
Write $L=\log T$ and $t=T-20\log L$. Take every third integer $K$
starting just above $\kappa t$ through a window of width $4\sqrt t$.
The counts $\lfloor(t+cK)/g\rfloor$ are distinct. At least
$\sqrt T/4$ choices survive for sufficiently large $N$. This use of
disjoint counts is important because ending the clock in a unit
interval costs a factor of order $T^{-1/2}$.

\subhead{A realizable boundary}
Start with the cell means $a_i=K\int_{i/K}^{(i+1)/K} f(s)\,\dd s$
up to the rounded join and then use mean $1/v$. Modify the means by
two triangular functions. With $\psi_w(x)=\max(0,w-|x|)$, the
modified means on the bend have the form
\[
 a_i-u\,\psi_w(a_i-(g-2w))
     +u'\,\psi_w(a_i-(1/v+2w)).
\]
Choose the amplitudes so that each change has total magnitude
$L/2$. This lowers the cumulative boundary in the interior while
returning to the original endpoint. The means remain nonincreasing.
In the first version the width was fixed in terms of the allowable error before $N$ tends
to infinity. The last reciprocal-mean increment can be larger than a
regular full-cell estimate because of the rounded join. We bound
it separately. See \code{TripleTentRealize}, \code{TripleLastCharge}
and \code{TripleShapeCost}. The integral comparison gives the same
$C$ as on the upper side.

\subhead{Finishing with enough admissible marks}
The entrance and curved walk end in $[H,2H]$. A relative occupation
bound controls the weighted sum of visits near the wall. The
remaining gaps satisfy a forward curved lower constraint and
two reverse linear constraints together with the endpoint condition
(\code{TripleTerminal}). For the mark test, use the last coordinate
where the three subsets differ. Two of them agree there. Their
last earlier disagreement gives a second coordinate. Fix the other
marks and integrate these two slots in order, testing the pair
before the possible extensions. The cap estimate bounds the loss.
The proof controls the total size and repeat-cell losses in the
same construction. Summing the disjoint counts compensates for
the terminal density cost.

\subhead{Conclusion}
The lower estimate \code{geometricLower} and upper estimate
\code{upperGeometry} use the same root. The arithmetic transfers
give \code{jointArithmetic}. Rounding $x$ down uses half the available
slack in \code{RealCount}. Finally
$R_{A+1}(x)\le S_A(x)\le R_A(x)$, and the half-open window excludes
exactly the triples with $f<Ad$. Monotonicity gives the uniform bounds by using $a$ and $b+1$ at the two ends.
This gives the first version of the estimate.

\newpage
\section{Quantitative remainder}\label{remainder}
The error in the final exponent has a useful asymmetric form. Put
\[
 P_A(x)=\frac{\log x-\log R_A(x)-\beta T-C T^{1/3}}{L}.
\]
The declaration \code{measuredError} supplies a constant $D$ for each
compact ratio interval as in Theorem~\ref{main}, with
\[
 -\frac{5\log L+D}{L}\le P_A(x)-p\le
 \frac{20(1-\beta)\log L+D}{L}.
\]
The lower estimate on the count gives the upper estimate on $P_A$.

\subhead{Lower bound}
Choose the tent width $w=1/L$. The mean profile falls with slope of
magnitude at most two. A band of width $w$ thus occupies at least
$w/2$ in the rank coordinate. With rounding, each tent has mass at
least $w^2 K/8$ once $wK\ge8$. Since $H=T^{1/3}$ eventually exceeds
any fixed multiple of $L^2$, the tents can move $L/2$ of mean while
keeping the changes of slope small. The visit allowance grows like
$1/w$, within the $L^2$ budget. The estimates on the variance, scaled
charges and their variation use one common set of bounds as $w$
shrinks. This uniformity is essential when using the walk estimate.

After summation over the disjoint counts, the unbounded loss comes
from shortening the clock by $20\log L$. This costs $L^{20}$ in
volume while recovering $L^{20\beta}$ in the exponential price.
See \code{FineTent}, \code{FineRealize}, \code{FineWindow},
\code{FineVolume} and \code{FineCount}.

\subhead{Upper bound}
Let $\mu(n,k)$ be the mean support size among the $B(n,k)$ words.
Symmetry gives $B(n-1,k)/B(n,k)=1-\mu(n,k)/n$ for $n>0$.
The mean is nondecreasing in the cap. If $\mu(n,k)<qn$ for
$0<q<2/3$, Pascal's recurrence bounds the ratio of old to newly
admitted words by $q/(2-3q)$. Induction then bounds $k-\mu(n,k)$
by the same quantity. With $q=1-\exp(-1/v)\le16/25$, eight suffices.
For $n\le K/q$ the mean at cap $K+8$ is therefore at least $qn$.

The auxiliary lower wall $\log B(n,K+8)-8\log 5$ is concave with
increments at least $1/v$ on the required range. Each cap increment
costs at most a factor five there. The actual search uses $K$.
Translating all arrivals to compare the walls changes just the first
gap, so the bounded translation cost is paid once. A fixed terminal
penalty now suffices. After summing over deficits and budgets, the
support radius contributes degree three and the displaced entrance
degree two in $L$. See \code{HardGrowth}, \code{HardWall},
\code{HardTransfer}, \code{HardTime} and \code{HardJoint}.
Together with the lower estimate and the endpoint comparison this
proves Theorem~\ref{main}.

\newpage
\section{Relation to earlier work}
Maier and Tenenbaum's theorem on close divisors, Stef's exceptional-set
estimates and Tenenbaum's survey \cite{MT,Stef,Ten} put the question
in the setting of divisor spacings. Keraitis \cite{Ker} treated
isolation of pairs. Our earlier paper \cite{Pair} concerned the case
where each window contains at most one divisor. The triple problem
allows close pairs. It requires controlling how many different
opportunities remain once a pair has been found.

Ford, Green and Koukoulopoulos \cite{FGK} develop the connection with
equal subset sums. The results of Hou and Zhao \cite{HZ} and Mao and
Song \cite{MS} concern close divisors of typical integers in shrinking
windows. Here the width stays fixed and we count the exceptional
integers. We leave the typical comparison of the closest pair and
triple spacings discussed in \cite{Ten} aside.

The appearance of Airy functions in this type of walk has substantial
precedent. Compare Mallein \cite[Theorem 2.1]{Mal} for time-dependent
walks, Maillard and Zeitouni \cite[Appendix A]{MZ} for diffusion
kernel estimates and Ioffe, Shlosman and Velenik \cite{ISV} for
confined walks. Our use requires control of the accumulated error for
a varying discrete walk, including the entrance and the terminal
weights, at the precision of the last term in \eqref{coeffs}.

\subhead{Certifying the numbers}
The enclosures in Section~\ref{coeff} refer to the exact quantities
in \eqref{coeffs}. The arithmetic uses rational intervals.
The Airy calculation brackets the initial slope by evaluating the
two fundamental solutions at a positive argument. Sign tests at
negative arguments, together with a Wronskian comparison, locate
the rightmost zero. The code checks power series tails and the
integer inequalities used in these tests. For the integral and
implicit root, polynomial residual bounds control the error of the
approximations. A lower bound on the change in the left side of
\eqref{balance} turns a residual into a root enclosure. The proof
then propagates the errors through the time conversion and all three
coefficients. See \code{AiryZeroDigits}, \code{ArcRoot},
\code{ArcCoefficient} and \code{TripleDigits}. Substituting the
rounded numbers for the exact constants in a limiting formula is
not justified.

\subhead{Verification and limits}
The proof archive contains 449 Lean modules and instructions for
reconstructing 14 additional PNT+ modules from pinned sources.
The main declarations use only propositional extensionality, classical
choice and the quotient axiom. See \code{PROOF.md} for the replay,
the exact dependency pins and the statement map. The formal proof
certifies the mathematical statements. The exposition, interpretation
of the literature and reproducibility scripts are outside the kernel.
This preprint has not undergone human peer review. We make no
historical priority claim.

\medskip
\noindent{\small Text and documentation \copyright\ 2026 Scott Leibrand,
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code and Lean proofs
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.
External dependencies retain their own licenses.}

\end{document}